\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\HH}{\mathcal H}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}

\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\spt}{\operatorname{supp}}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\absA}[1]{\lvert #1\rvert_A}

\newcommand{\del}{\partial}
\newcommand{\dif}{\mathrm d}
\newcommand{\Bcal}{\mathcal B}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={A Quantitative Locality Obstruction to Gravitational Constraint Closure in Lattice Gauge Theory},pdfsubject={Gauge-invariant response on a fixed physical energy window},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries A Quantitative Locality Obstruction to\\[.12em] Gravitational Constraint Closure in\\[.12em] Lattice Gauge Theory}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can two gravitational brackets close with a spatially local
coupling to a lattice gauge Hamiltonian? We study the matter
equation at the first order containing matter commutators, with
untruncated electric fields on a periodic cubic lattice.
On a fixed energy window above the Gauss-invariant minimum we
recover a first difference of the lapse from a double commutator.
Uniformly local recovery at all frequencies is equivalent to
local detection of a single checkerboard pattern.
Two brackets eliminate the unknown spatial generator and require
a response to second differences of the lapse. With a fixed
normalization the resulting axial response has distance $L/4$
from constants in $\ell^1$. In three dimensions the measured
absolute response on every sufficiently large annulus of radius
$R$ is at least $cR$. A finite-volume solution attains the
critical decay $O((1+r)^{-2})$ and the weak $\ell^{3/2}$
endpoint. Only the time generator enters the response bound.
With zero uniform spatial charges the same decay is attainable
for all bounded generator tests. The energy window need not be
small, and the lattice spacing is fixed.
\end{abstract}

\section{Introduction}
A lattice energy density defines a generator $A_N$ for every
spatially varying rate of time evolution $N$, called a lapse.
The uniform lapse gives the Hamiltonian $H$. If the commutator
$[H,A_N]$ is to generate a spatial displacement, its commutator
with $H$ must also pass a second test. A correction that couples
the matter Hamiltonian to the geometry enters both tests.
How rapidly can this coupling decay with distance?

Here is the source of a discrepancy of one spatial derivative.
For a lapse depending on one coordinate the two tests imply,
up to the bracket errors,
\[
             [H,[H,A_N]]=B_{\Delta N}.
\]
The right side depends on a second difference. We will recover
a \emph{first} difference of $N$ from the left side by a
measurement confined to a volume-independent physical energy
window. Here a measurement means a bounded linear combination of
matrix elements on an energy block. It ignores scalars. A nonzero
effect on the full link Hilbert space alone would be insufficient
for this conclusion. The electric momenta are unbounded and
individual link operations can leave the physical space.

We use two closed electric circulations and an independent
Fourier projection in the center of the link group. Their joint
effect on the double commutator isolates one magnetic plaquette.
Each operation preserves the Gauss law. To control the energy
we filter four bounded operators separately, retaining a nested
commutator. Filtering blurs the derivative that was isolated
beforehand. We show that the error is a small, rapidly decreasing
matrix acting on gradients. Inverting this matrix calibrates the
measurement exactly. The chosen splitting of the energy need
not be translation invariant.

\paragraph{Principal results.}
Theorem~\ref{thm:main} gives a long-wave obstruction and a
matching decay power. Its two ingredients admit sharper forms.
First, Theorem~\ref{thm:read} recovers gradients away from
one frequency corner. Theorem~\ref{thm:criterion} reduces full
local recovery to detecting the checkerboard lapse itself.
Assigning magnetic energy to a corner of each square passes
this test. Sharing all energy evenly between neighboring sites
loses one nonconstant mode. Even after deleting that mode, the
inverse can have a long tail. We determine its cost separately.

Second, the one-dimensional profile in Theorem~\ref{thm:profile}
leads to a three-dimensional question. Could the long-range
response be confined to a few distances or an exceptional set
of directions? Theorem~\ref{thm:shell} gives a lower bound on
each annulus by testing a lapse which is affine inside and zero
outside. It uses the physical response directly, without any
choice of local operator expansion. Theorem~\ref{thm:solve}
attains the bound by solving for the mixed terms. A Green
function on a product of two tori controls the two-lapse terms.
Theorem~\ref{thm:cross} gives a separate long-wave argument
for more general electric densities.

\paragraph{What is tested.}
The physical subspace in this paper is the invariant space for
the \emph{internal} gauge group. The gravitational constraints
are being tested on this space. We do not impose them on the
states before testing their brackets. The matter equation used
below is necessary for a specified expansion, and solving it
does not solve the higher orders. Throughout, the lattice
spacing, couplings and excitation ceiling stay fixed as the
box grows. In particular the result does not concern a window
shrinking to the ground space.

\paragraph{Relation to earlier work.}
The continuum interpretation of the brackets comes from
hypersurface deformations \cite{Teit,BDS}. Discrete systems can
admit exact deformation algebras in particular sectors
\cite{BD}. In spherical lattice loop quantization Kagan
\cite[Secs.~2--4]{Kagan} tests another commutator after constructing
a candidate spatial generator and finds terms with increased
support. Lang and Schander \cite[Secs.~5--6]{LS} compute anomalies
in a classical discretization as a function of the lattice spacing.
In our calculation the spatial generator can be arbitrary. The
bound is on matrix elements of the matter equation as the
wavelength grows at fixed spacing.

Other routes to nonlocality use a different input. The condition
in \cite{DKS} is invariance under changes of triangulation for
a Regge measure. The energy in the argument of Marolf
\cite{Marolf} is expressed as a boundary observable in an
effective description. Our lattice is periodic and the relevant
coefficient comes from a bulk square. The lattice no-go
theorem of Kato, Sakamoto and So \cite{KSS} assumes an exact
Leibniz rule. Our proof requires no such property of a
difference operator acting on products.

The Hamiltonian setting goes back to Kogut and Susskind
\cite{KS}. Local propagation with unbounded on-site terms
and energy filtering of bounded operators are established
techniques \cite{NS,NSY,GR,BDN}. For a related discussion of
propagation with dynamical gauge links and fermions see also
\cite{Craig}. Here we need a uniform estimate after inserting
a second-order differential form and, separately, its commutator
with $H$. We give the estimates, including the distinction between
strong and norm convergence, in Section~\ref{sec:filter}.

Two analytic facts have close precedents. Off-diagonal
localization under matrix inversion is classical
\cite{Jaf,GK}. We need only a small perturbation of the
identity. The substantive step is obtaining this perturbation
on gradients with constants uniform in the physical window
and the volume. The power $r^{1-d}$ for a first difference
of an elliptic Green function in dimension $d$ is also
familiar, including periodic estimates
\cite[Theorem~1 and Remark~2]{MO}. Our lower bound applies
to every solution of the two time equations, including ones
not constructed from a Green function. We prove the elementary
constant-coefficient kernel estimate used for attainment.

\paragraph{Source of the argument.}
The model and the expansion are from \cite[Vol.~13, S07, Eq.~(1)
and Vol.~14, S10, P726]{RD}. The loop signal, the fixed-window
obstruction, the asymptotic profile and a comparison on a finite
torus appeared in \cite[Vol.~14, S10, \S\S637--643, P776--P787]{RD}.
We give a self-contained proof. The present treatment adds exact calibration and its
frequency limits, the finite-size constants, the sharp spatial
decay and summability bounds, a simultaneous construction for
bounded generator tests and the extension to central electric
cross terms. The constants $1$ in the gradient identity and $1/4$ in
the spatial cost refer to the specified normalization of the
measurement.

\section{The model and the question}\label{sec:model}
\subsection{Links and energies}
Let $\Lambda=(\Z/L\Z)^3$ have even side $L$, sufficiently large.
All distances are periodic lattice distances. We orient links
in the positive coordinate directions. A link $e=(x,x+e_i)$
carries $L^2(G)$ with normalized Haar measure, where
\[
 G=(SU(3)\times SU(2)\times U(1))/\Z_6,\qquad
 (\exp(2\pi\ii/3)I_3,-I_2,\exp(\ii\pi/3))
\]
specifies the generator of the quotient. Sites carry finitely
many fermion modes. Even local operators with disjoint supports
commute. Include a link in the support of its initial site when
measuring distances. Local gauge transformations act at the
two ends of a link by left and right translations, and on the
matter by the site representations. Write $\HH_{\rm ph}$ for
the invariant space. All physical norms use the inherited
inner product.

Let $X_{e\alpha}$ be invariant skew derivatives in an
orthonormal basis for a bi-invariant metric, with $X_{e0}$ the
derivative of the central angle of period $2\pi$. Write
\[
 n_e=-\ii X_{e0},\qquad D_e=-\sum_\alpha X_{e\alpha}^2.
\]
The Casimir $D_e$ commutes with every invariant derivative.
Take $\lambda>0$, the representation $Q=(3,2)_1$, and
\begin{equation}\label{eq:H}
 H=\lambda\sum_e D_e+V,\quad
 V=\lambda^{-1}\sum_\square
       \big(1-\tfrac16\operatorname{Re}\tr Q(g_\square)\big)+V_{\rm m}.
\end{equation}
There is one orientation per square, with $g_\square$ the
ordered holonomy. The subscript of $Q$ is the central charge.
The operators in $V$ are smooth matrix multiplication on the
links. They include their action on matter. We require the
following local hypotheses.
\begin{enumerate}
\item $V_{\rm m}$ is a sum of gauge-invariant even Hermitian
terms of fixed range, with a bounded number per center and
uniform bounds on norms and each fixed number of derivatives.
No term has the oriented four-link Fourier mode selected in
Lemma~\ref{lem:mag}. Site terms and hops on one link suffice.
\item There is a physical ground state, possibly mixed, with
$\av{D_e}\le C$ uniformly in $e,L$. We explain below why this
holds for the translation invariant model.
\end{enumerate}
All local bounds in this paper are uniform in $L$. By compact
ellipticity each finite box has a smooth eigenbasis and finite
spectral multiplicities. Restriction to the invariant subspace
commutes with spectral projection. Set
\begin{equation}\label{eq:window}
 E_0=\min\sigma(H|_{\HH_{\rm ph}}),\quad
 P_A=\one_{[0,A]}(H|_{\HH_{\rm ph}}-E_0),\quad
 \absA Z=\inf_{c\in\C}\|P_A(Z-cI)P_A\|.
\end{equation}
Only external vectors are restricted. Products such as $[H,[H,A_N]]$
are formed before taking matrix elements. If a form is defined
only on pairs of eigenvectors, its commutator with $H$ has entries
$(E_a-E_b)Z_{ab}$.

\begin{example}[The two matter layers of \cite{RD}]\label{ex:matter}
Use two spins in each layer for each of
$(3,2)_1,(\bar 3,1)_{-4},(\bar 3,1)_2,(1,2)_{-3},(1,1)_6$.
The resulting site column $c_x$ has 60 components. With $\tau_1,\tau_3$
layer Pauli matrices, spin matrices $S_j=(\sigma_1,\sigma_3,\sigma_2)_j$
and the direct sum transport $U_e$, take
\[
 V_{\rm m}=\sum_x(3c_x^*\tau_1c_x-MP_{s,x})
 -\tfrac12\sum_{e=(x,x+e_j)}
 \big(\epsilon_e c_x^*(\tau_1+\ii\tau_3S_j)U_e c_{x+e_j}
                +\text{adjoint}\big).
\]
Here $M>0$, $P_{s,x}$ is a translated even singlet projection
on the second layer, and $\epsilon_e$ implements the three
antiperiodic seams. The argument works for any such on-site
projection. Translations lifted to signed fermion shifts commute
with $H$ and the Gauss projection. The constant link wave
function times the empty matter vector is an invariant trial
state with energy at most $CL^3$. Since $\|V\|\le CL^3$, the
normalized ground projection on $\HH_{\rm ph}$ gives
$\lambda\sum_e\av{D_e}\le CL^3$. Translation symmetry makes
each directional sum uniform over its starting sites. This proves
the required link bound, including in the presence of degeneracy.
\end{example}

Fix a purification $\Omega$ of the chosen ground state with a
finite spectator space if necessary. All operators act trivially
on the spectator, and $(H-E_0)\Omega=0$. The use of the ambient
link and matter space in estimates will never require positivity
of $H-E_0$ there.

\subsection{Local splittings and the geometric variables}
A real lapse $N$ gives the Hermitian matter generator
\begin{equation}\label{eq:AN}
 A_N=\lambda\sum_e a_e(N)D_e+F_N,\qquad
 a_e(N)=\tfrac12(N_x+N_{x+e_i}),\qquad F_N=\sum_xN_x F_x .
\end{equation}
The $F_x$ are Hermitian even gauge-invariant smooth local multipliers
centered at $x$, with uniform range, norm and derivative bounds
and $\sum_x F_x=V$. We extend real tests by complex linearity when using Fourier modes.
The four-link exclusion applies to $V_{\rm m}$
alone. Individual $F_x$ may contain magnetic plaquettes.
Thus $A_1=H$. We allow arbitrary such splittings, including
ones that break translation symmetry. Constants may depend on
the common bounds for the splitting.

Write $X=(N,\beta)$ for a lapse and a spatial shift. The shift
component $\beta_i$ lies on $i$-link centers. Use the difference
$\del_i$ between nearest neighbors evaluated on the grid midway
between them. Each application toggles the half offset in
coordinate $i$. These differences commute. Write $\Delta=\sum_i
\del_i^2$. Diagonal entries of the symmetric tensors $h,P$ are
at sites and off-diagonal entries $ij$ are at $ij$ face centers.
Use the flat geometric variation, for fixed real $\chi\ne0$,
\begin{equation}\label{eq:K}
 K_X=(\del\beta+(\del\beta)^t,\,
                (\del\del N-I\Delta N)/(2\chi)).
\end{equation}
For $Y=(M,\gamma)$ set
\begin{equation}\label{eq:s}
 \begin{split}
 s_N(X,Y)&=\beta\cdot\del M-\gamma\cdot\del N,\\
 s_i(X,Y)&=\beta\cdot\del\gamma_i-\gamma\cdot\del\beta_i
                        +N\del_i M-M\del_i N .
 \end{split}
\end{equation}
Interpolate each factor to the output grid before multiplication
by averaging the two nearest values in each mismatched coordinate.
Only $s(t,X)=(0,\del N)$, $t=(1,0)$, is needed for the lower bound.

Let $m_X=A_N+D[\beta]$, where $D$ is an arbitrary real linear
Hermitian spatial generator, distinct from the link Casimirs
$D_e$. A mixed term $w_X(z)$ is linear in the test and in
$z=(h,P)$, with Hermitian values on real inputs. We call
$w_t$ the time vertex, namely the linear response of the
uniform time generator to the geometry. The raw residual is
\begin{equation}\label{eq:raw}
 \RR(X,Y)=[m_X,m_Y]-\ii m_{s(X,Y)}
                    -\ii w_Y(K_X)+\ii w_X(K_Y).
\end{equation}
For example, expand a constraint as
$C_X=g_X+\epsilon(G_X+m_X)+\epsilon^2(J_X+w_X)+\cdots$
with $g_X,G_X,J_X$ purely geometric, matter on an independent
factor and $[z,g_X]/\ii=K_X$. The matter part of
$[C_X,C_Y]-\ii\epsilon C_{s(X,Y)}$ at order $\epsilon^2$
is \eqref{eq:raw} modulo scalars. This explains the normalization
and the choice of quotient in \eqref{eq:window}. The equations
do not assume a Jacobi identity for \eqref{eq:s} on the entire grid.

\subsection{Elimination and locality}
Write $R_N=\RR(t,(N,0))$ and $R_\beta=\RR(t,(0,\beta))$,
with the argument type understood. Set
\begin{equation}\label{eq:ZU}
 Z_N=[H,[H,A_N]],\qquad
 \Bcal(N)=w_t(K_{(0,\del N)})-\ii[H,w_t(K_{(N,0)})].
\end{equation}

\begin{lemma}[Elimination]\label{lem:elim}
On the physical energy eigenvectors,
\begin{equation}\label{eq:elim}
              [H,R_N]+\ii R_{\del N}=Z_N-\Bcal(N).
\end{equation}
If $N$ depends only on $x_1$, then $\Bcal(N)=B_{\Delta N}$ with
\begin{equation}\label{eq:B}
 B_g=\ii[H,U_g]+V_g,\qquad
 U_g=w_t(0,g(E_{22}+E_{33})/(2\chi)),\quad
 V_g=w_t(2g E_{11},0).
\end{equation}
Here $E_{ij}$ are spatial matrix units and $V_g$ denotes a response.
\end{lemma}
\begin{proof}
Since $K_t=0$, the two residuals are
$[H,A_N]-\ii D[\del N]+\ii w_t(K_{(N,0)})$ and
$[H,D[\del N]]+\ii w_t(K_{(0,\del N)})$. The spatial terms cancel.
On the axis the momentum variation is
$-(E_{22}+E_{33})\Delta N/(2\chi)$ and the metric variation is
$2E_{11}\Delta N$.
\end{proof}

We now specify the locality assumption. A unit local form at $x$ is
\begin{equation}\label{eq:form}
       X^* a Y,\qquad X,Y\in\{1,X_{e\alpha}\},\qquad \|a\|\le1 .
\end{equation}
The two link indices, when present, and the support of the
bounded even operator $a$ lie within a fixed distance of $x$.
The expression acts by pairing $X$ and $Y$ on the two external
vectors. In particular $a$ need not be a smooth multiplier.
Only the final physical forms must be invariant.
For a unit geometric component at $y$, write the time vertex as
a sum of forms at matter centers $x$. If the sum of absolute
coefficients at each $x$ is bounded by $\omega(\dist(x,y))$,
we call $\omega$ an envelope. We identify each staggered grid
with its cell labels for this definition. Uniform locality
means a bounded envelope of fixed finite support. A decay
claim for an envelope concerns the existence of a representation
with these bounds. All envelopes are bounded functions of the
integer separation, common to all volumes and both slots.

\paragraph{Three different norms.}
The quotient norm in \eqref{eq:window} tests all matrix
elements in an energy block after subtracting a scalar.
A calibrated row reads a single linear combination of these
entries. The envelope instead measures the absolute coefficients
of a spatial representation. A lower bound on a calibrated
row bounds the quotient norm from below. Passing from a
coefficient envelope to a row bound will require the spatial
estimate of Proposition~\ref{prop:filter}. This distinction
matters even for a unit input wave since a sum of local
operators can have a norm growing with the volume.

\begin{theorem}[Locality obstruction and sharp decay]\label{thm:main}
For \eqref{eq:H}--\eqref{eq:AN} there is a finite $A$ independent
of $L,D,w$ with the following properties. Write
\begin{equation}\label{eq:wave}
 N_q(j)=\sin(q(j-\tfrac12)),\quad
 \gamma_q(j+\tfrac12)=e_1\cos(qj),\quad
 q=2\pi n/L,\quad 0<q\le\pi,\quad d=2\sin(q/2).
\end{equation}
Thus $\del N_q=d\gamma_q$ and $\Delta N_q=-d^2 N_q$.
\begin{enumerate}
\item For any $D,w$,
\[
 C\big(\absA{R_{N_q}}+d\,\absA{R_{\gamma_q}}\big)
            +C d^2\absA{B_{N_q}}\ \ge\ d .
\]
In particular a weighted error $o(q)$ forces a response of
order at least $1/q$ on this window.
\item If $w_t$ is uniformly local, for all sufficiently small
positive allowed $q$,
\begin{equation}\label{eq:lower}
        \absA{R_{N_q}}+d\,\absA{R_{\gamma_q}}\ge c q.
\end{equation}
At $q=2\pi/L$ the same bound holds under the weaker assumption
$\omega(r)=o((1+r)^{-2})$ uniformly in the boxes.
\item Conversely, there are $D,w$ with $\RR(X,Y)=0$ on the
smooth physical core for all tests, for which $w_t$ has envelope
$C(1+r)^{-2}$. The construction leaves $H,A_N$ unchanged.
With zero uniform spatial charges this envelope can be
imposed simultaneously on every $w_Y$ with $\|Y\|_\infty\le1$.
\end{enumerate}
\end{theorem}

The order in part 1 refers to a lower bound on a compressed
operator. The matching upper bounds below are for a normalized
linear measurement and for coefficients. We do not identify an
extensive operator norm with either of them.

\section{A magnetic signal from two closed circulations}\label{sec:mag}
\subsection{The mixed difference}
For a signed integer circulation $c$ on the links let $W_c$ be
multiplication by $\prod_e \det(\bar g_{3,e}\exp(2\ii\theta_e))^{c_e}$,
using lifts $g_e=[g_{3,e},g_{2,e},\exp(\ii\theta_e)]$.
The determinant is $\exp(6\ii\theta_e)$, a character of the
quotient. At each vertex the endpoint phases cancel because
$c$ has zero divergence. Thus $W_c$ is unitary on $\HH_{\rm ph}$.
For real edge vectors $b$ set
\[
 S_b=\sum_e b_e n_e,\quad \delta_b M=[S_b,M],\quad
                     \nabla_c Z=W_c^*ZW_c-Z .
\]
Multiplication of vectors such as $a c$ is componentwise, with
$a=a(N)$. These operations are distinct from spatial differences.

\begin{lemma}\label{lem:diff}
For two integer circulations $p,r$,
\begin{equation}\label{eq:diff}
 \nabla_p\nabla_r Z_N=(12\lambda)^2
       \big(2\delta_p\delta_r F_N-\delta_p\delta_{a r} V
                                      -\delta_r\delta_{a p} V\big).
\end{equation}
In particular all remaining derivatives act on coefficients.
\end{lemma}
\begin{proof}
Conjugation by $W_c$ shifts $n_e$ by $6c_e$. It adds
$12\lambda S_c+36\lambda |c|^2$ to $H$ and
$12\lambda S_{ac}+36\lambda\sum a_e c_e^2$ to $A_N$.
These increments commute with each other and all electric
sums. Terms cubic in increments vanish. The mixed difference
retains the cross terms in the two copies of $H$ and the
two cross terms with one increment of $A_N$. The latter have
a minus sign from $[V,S_{ac}]$. This gives \eqref{eq:diff}
on the smooth core.
\end{proof}

\subsection{The choice of squares}
At $x$ choose distinct directions $i,j$ and let $k$ be the
remaining one. Orient an $ij$ square $r$ first along $+e_i$
and then along $+e_j$. For $p$ add the two $jk$ squares
based at $x$ and $x+e_i$, each starting with $+e_j$.
Figure~\ref{fig:loops} shows how the orientations are used.
The two common edges are parallel. They have opposite signs
in $r$ and the same sign in $p$. In site labels put
$\partial_i^+N(x)=N(x+e_i)-N(x)$ and $T_jN(x)=N(x+e_j)$.
Then
\begin{equation}\label{eq:pair}
 p\cdot r=0,\qquad |r|^2=4,\qquad
 r\cdot(a p)=\tfrac12(1+T_j)\partial_i^+N(x)=:M_{ij}N(x).
\end{equation}
The notation on the right means that the averaging acts on the
difference as a function of its starting site. In particular
$M_{ij}N=\partial_i^+ N$ for a lapse along $i$ alone.

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(310,121)
\put(25,17){\makebox(0,0)[r]{$x$}}
\put(154,11){\makebox(0,0)[t]{$x+e_i$}}
\put(95,45){\makebox(0,0){$r$}}
\put(6,50){\makebox(0,0)[l]{$-1$}}
\put(128,50){\makebox(0,0)[l]{$+1$}}
\linethickness{0.85pt}
\put(34,18){\vector(1,0){116}}
\put(150,18){\vector(0,1){64}}
\put(150,82){\vector(-1,0){116}}
\put(34,82){\vector(0,-1){64}}
{\color{blue!55!black}
\put(39,18){\vector(0,1){64}}
\put(39,82){\vector(3,2){39}}
\put(78,108){\vector(0,-1){64}}
\put(78,44){\vector(-3,-2){39}}
\put(155,18){\vector(0,1){64}}
\put(155,82){\vector(3,2){39}}
\put(194,108){\vector(0,-1){64}}
\put(194,44){\vector(-3,-2){39}}
\put(58,64){\makebox(0,0){$p_1$}}
\put(174,64){\makebox(0,0){$p_2$}}
\put(230,91){\makebox(0,0)[l]{$p=p_1+p_2$}}}
\put(238,29){\vector(1,0){42}}
\put(238,29){\vector(0,1){41}}
\put(238,29){\vector(3,2){33}}
\put(285,29){\makebox(0,0)[l]{$i$}}
\put(238,75){\makebox(0,0)[b]{$j$}}
\put(274,55){\makebox(0,0)[l]{$k$}}
\end{picture}
\caption{The two shared edges are drawn twice with a small offset.
The black circulation has opposite signs on them. Both blue
circulations go up the shared edge. The unweighted pairing is
zero and the weighted pairing compares the two vertical energies.}
\label{fig:loops}
\end{figure}

On $I=\spt p\cup\spt r$ let
$T_\theta=\exp(\ii\sum_{e\in I}\theta_e n_e)$ and define
\[
 \mathcal C_r(Z)=\int e^{-\ii r\cdot\theta}
                             T_\theta Z T_\theta^*\,\dif\theta .
\]
We use normalized circle measures. Central translation commutes
with both endpoint actions. It can change the energy.

\begin{lemma}[Plaquette signal]\label{lem:mag}
Let $F=\tr Q(g_r)$. Assume the Fourier coefficient of $V_{\rm m}$
on the four links of $r$ at the signed frequency $r$ is zero
as an operator on the other variables, for every oriented square.
Then
\begin{equation}\label{eq:mag}
 \mathcal C_r(\nabla_p\nabla_r Z_N)=48\lambda\, M_{ij}N(x) F,
                  \qquad \|F\Omega\|^2\ge c_0>0
\end{equation}
uniformly in the box, site and directions.
\end{lemma}
\begin{proof}
For $b$ supported in $I$, Fourier projection replaces $\delta_b$
by $b\cdot r$. The two terms containing $\delta_p$ in
\eqref{eq:diff} disappear even for an arbitrary allowed $F_N$.
Every other face misses at least one of the four links.
The part of $V$ with the specified orientation is $-F/(12\lambda)$,
since $Q$ has charge one. Thus the surviving coefficient is
$(12\lambda)^2\,4/(12\lambda)=48\lambda$.

For the lower bound let $\Pi_R$ project the four links onto
$\sum_{e\in r}D_e\le R$ in their Haar space. Its finite-rank
kernel has constant diagonal $d_R=\rank\Pi_R$ by independent
link translations. The other variables are spectators. For a
measurable four-link set $S$, Cauchy--Schwarz in an orthonormal
basis of $\Pi_R$ gives
\[
 \|\one_S\Omega\|^2\le 2d_R\,\mathrm{Haar}(S)
                     +2R^{-1}\sum_{e\in r}\av{D_e}.
\]
The real analytic function $|F|^2$ is nonzero at the identity.
Its zero set has measure zero on the connected group product.
First choose $R$ large and then $\eta>0$ small so that
$S=\{|F|<\eta\}$ has probability at most $1/2$.
This gives $c_0=\eta^2/2$.
\end{proof}

The projection $\Pi_R$ is used only for this estimate. No
electric cutoff enters the bracket. A one-link matter hop,
with any central charge, cannot have the selected four-link
frequency.

\section{A measurement on a fixed energy window}\label{sec:filter}
\subsection{Filtering four operators}
Choose a real even smooth function $\ell$ supported in $(-1,1)$,
equal to one near zero. With $\ell(u)=\int k(s)e^{\ii su}\dif s$
put
\[
 \tau_v(U)=e^{\ii vH}Ue^{-\ii vH},\qquad
 U^{(b)}=\int k(s)\tau_{s/b}(U)\,\dif s,\quad b\ge1,
                 \qquad U^{(\infty)}=U .
\]
These are strong integrals of bounded operators. The filter
multiplies a matrix entry by $\ell((E_a-E_b)/b)$ and has norm
at most $\|k\|_1$ as a map on bounded operators. All absolute
moments of $k$ are finite.

Set $L_\theta=W_pW_r T_\theta^* F$, $C_\theta=T_\theta^*$.
For the plaquettes indexed by $\nu=(x,i,j)$ write
\begin{align}
 \mathcal T_{\nu,b}(Z)
   &=\int e^{-\ii r\cdot\theta}
       \left\langle L_\theta^{(b)}\Omega,\,
       [[Z,W_p^{(b)}],W_r^{(b)}]C_\theta^{(b)}\Omega
                                      \right\rangle\,\dif\theta ,
                                      \label{eq:four}\\
 \LL_{\nu,b}(Z)
   &=\tfrac12\big(\mathcal T_{\nu,b}(Z)+
                             \overline{\mathcal T_{\nu,b}(Z^*)}\big).
                                      \label{eq:real}
\end{align}
The inner product is linear in its second entry. Both expressions
are read by expansion as forms. The second is complex linear
and real on Hermitian inputs. In the following estimates the
support of the four operators has fixed diameter.

\begin{lemma}[External support]\label{lem:support}
$\LL_{\nu,b}$ vanishes on scalars. For $b<\infty$ and $A=3b$,
\begin{equation}\label{eq:upper}
             |\LL_{\nu,b}(Z)|\le C\absA Z .
\end{equation}
At infinite bandwidth,
\begin{equation}\label{eq:inf}
 \LL_{\nu,\infty}(Z_N)=a_\nu M_{ij}N(x),\qquad
 a_\nu=48\lambda\|F\Omega\|^2\in[a_*,a^*],\quad a_*>0 .
\end{equation}
\end{lemma}
\begin{proof}
A scalar commutes with the inner operator. After expansion each
vector beside $Z$ starts at the physical ground and contains at
most three filtered factors or adjoints. Each transfers at most
$b$ in energy. This proves \eqref{eq:upper}, also with the
spectator. Without the filters,
$(W_pW_r)^*[[Z,W_p],W_r]=\nabla_p\nabla_r Z$.
The remaining expectation is $\langle F\Omega,\mathcal C_r
(\nabla_p\nabla_r Z_N)\Omega\rangle$. Use Lemma~\ref{lem:mag}.
\end{proof}

\subsection{Uniform spatial and bandwidth estimates}
The next estimate is needed because $Z_N$ itself is extensive.
We call a form \eqref{eq:form} smooth if $a$ is a smooth
multiplication matrix with the uniform bounds of Section~\ref{sec:model}.
Let $R$ be the distance from its center to the support of the
measurement.

\begin{proposition}\label{prop:filter}
For each $m\ge0$ and any unit local form $Z$,
\begin{equation}\label{eq:tails}
 |\LL_{\nu,b}(Z)|+b^{-1}|\LL_{\nu,b}([H,Z])|
                             \le C_m(1+R)^{-m},\qquad 1\le b<\infty .
\end{equation}
For smooth unit forms,
\begin{equation}\label{eq:rate}
 |(\LL_{\nu,b}-\LL_{\nu,\infty})(Z)|
                         \le C_m b^{-1}(1+R)^{-m}.
\end{equation}
All constants are independent of the volume. In the commutator
of a form with $H$ we use the eigenvector convention.
\end{proposition}

\begin{proof}
We give details in three steps. Work in the ambient Hilbert
space for the estimates, including when intermediate factors
do not preserve the gauge symmetry.

\emph{Propagation and one derivative.}
For bounded local even $a,U$ with separated supports of bounded
size, the interaction picture for $\lambda\sum_e D_e$ gives
\begin{equation}\label{eq:LR}
 \|[a,\tau_s U]\|\le C\|a\|\|U\|
              \min(1, |s| e^{v|s|-cR}).
\end{equation}
Here $R$ is the separation. To see the estimate, the free
evolution preserves each support, and the interactions in
the interaction picture have unchanged norms and ranges.
In the differential equation for the commutator remove the
homogeneous commutator term by unitary conjugation. The
integral terms are bounded by twice the initial operator norm
times the commutator bounds for interactions meeting its support.
Iteration yields overlapping chains from the initial to the
final support. The sum of norms of interactions through a site
and the number of sites per interaction are bounded. Chains of
length $n$ thus cost at most $C C_1^n |s|^n/n!$ after dividing
by the two norms. They require $n\ge1$ and $nR_0\ge R$ for
a fixed range $R_0$. Weighting by $e^{c(nR_0-R)}$ proves
\eqref{eq:LR} with the trivial bound. This argument uses strong
integrals and even commutation, as in the propagation estimates
of \cite{NSY,GR}. See also \cite[Theorem~3.1]{CAR} for the
even fermionic bound.

For one derivative $X=X_{e\alpha}$, $[X,H]=[X,V]$ is a bounded
multiplier supported near $e$. On the smooth core,
\begin{equation}\label{eq:transport}
 [X,\tau_s U]=\tau_s[X,U]+
 \ii\int_0^s\tau_{s-u}\big[[X,H],\tau_u U\big]\,\dif u .
\end{equation}
This follows by differentiating with respect to $s$ and solving
the resulting inhomogeneous equation. Finite-volume ellipticity
and the spectral calculus preserve the smooth core. Each of
the four letters in \eqref{eq:four}, including its adjoint,
has bounded commutator with $X$, uniformly in $\theta$.
Central translations commute with every $X$. Thus the left
side of \eqref{eq:transport} extends with norm $C(1+|s|)$.
A product of at most four evolved letters on $\Omega$ has
one-derivative norm at most $C W$, $W=1+\sum_\alpha|s_\alpha|$
for the four times. This follows by the product rule and the
ground electric bound. For each adjacent vector $\psi$ in the
expanded bracket, $\|\psi\|+\|X\psi\|\le CW$ is integrable
against the absolute kernels. The same holds with one
differentiated kernel after removing its bandwidth factor.
The graph norm of the closed derivative therefore permits
interchanging the time integrals with these form pairings.

\emph{Distant forms.}
Expand the commutator with $\tau_s W_p$ by the product rule
in $X^*aY$. One factor is a commutator of $a$, $X^*$ or $Y$
with this letter. For $a$ apply \eqref{eq:LR}. For a distant
derivative the first term in \eqref{eq:transport} vanishes,
and \eqref{eq:LR} applies to the local insertion $[X,H]$.
Consequently this factor is bounded by
\[
            C|s|(1+|s|)^k\min(1,C e^{v|s|-cR})
\]
after adjusting the constants. Indeed for $|s|\le1$ one uses
the explicit factor $|s|$ in \eqref{eq:LR} or the integration
length in \eqref{eq:transport}. For $|s|\ge1$ one also has the
global polynomial bound. A second commutator on this factor
preserves smallness. If it acts elsewhere, the first small
factor remains. Uncommuted derivatives occur only at the
outside of the form, at most one on each side. These expansions
are valid for bounded $a$ by moving the derivatives onto the
external vectors. No derivative of $a$ is needed.

The integrand is therefore bounded by
$C |s| W^{k'}\min(1,C e^{vW-cR})$. Put $s_\alpha=t_\alpha/b$,
where $s$ is the time of $W_p$. Split the integral at
$\sum|t_\alpha|=cR/(2v)$, increasing constants for bounded $R$.
The four absolute Schwartz kernels yield
$C_m b^{-1}(1+R)^{-m}$. The unfiltered value is zero at these
distances. At bounded $R$ the one-derivative bounds alone give
$O(1)$ after integration.

For $[H,Z]$ use Jacobi to move $H$ through the two brackets
and then to the ground vectors. The ground energies cancel.
In each remaining term one letter is replaced by its commutator
with $H$, which differentiates the rescaled time kernel up to
a constant of modulus one. After the factor $b$ is extracted
the kernels again have all absolute moments. This calculation
can be done on the finite spectral supports of the vectors in
the expanded expression. The same distant-form estimate applies
even if the inner letter is differentiated. This proves
\eqref{eq:tails}.

\emph{Nearby smooth forms.}
For a character loop $U=W_c$ the free electric evolution is
\[
 \tau_s^0(U)=U\exp\big(\ii s\lambda(12 S_c+36|c|^2)\big).
\]
It stays on the loop. Duhamel's formula gives
$\|\tau_s U-\tau_s^0 U\|\le C|s|$ since only terms of $V$
meeting the loop contribute. For $U=W_p,W_r$ and bounded times,
\begin{align*}
 \|[a,\tau_s U]\|&\le C|s|,&
 [X,\tau_s U]&=c_X(U)\tau_s U+O(|s|),\\
 \|[\tau_s W_p,\tau_u W_r]\|&\le C(|s|+|u|).
\end{align*}
The free evolution translates a smooth coefficient by central
angles of order $|s|$, and translates another character by
a scalar phase. The derivative formula follows from
$[X,U]=c_X(U)U$ and \eqref{eq:transport}.

In the double commutator every term except
\[
 [X^*,\tau_s W_p]\,a[Y,\tau_u W_r]
       +[X^*,\tau_u W_r]\,a[Y,\tau_s W_p]
\]
contains a small multiplier commutator or a double commutator
on a derivative. Its expectation is $O(|s|+|u|)$ when all
times have modulus at most one. The displayed terms are
bounded, with an absent derivative giving zero. After replacing
derivative commutators by the leading multiples of the evolved
letters, replace these letters from right to left on each
vector. If $D$ is any resulting unevolved local product and
$U$ a letter, then
\[
 \|(\tau_s U-U)D\Omega\|\le |s|
 \big(\|(H-E_0)UD\Omega\|+\|U\|\|(H-E_0)D\Omega\|\big)
 \le C|s|.
\]
Indeed commuting $H$ past a smooth local product of multipliers
and central translations requires only one derivative on
$\Omega$. Integrating gives $O(b^{-1})$, with larger times
controlled by the polynomial bounds and Schwartz tails.
This uses strong convergence on the indicated vectors. It
does not require norm convergence of an evolved character
to its initial value. This proves \eqref{eq:rate}.
\end{proof}

\section{Exact recovery of the gradient}\label{sec:inverse}
Center every grid at its integer cell label for the Fourier
transform. Let $\pi_*=(\pi,\pi,\pi)$ on the momentum torus,
and fix $0<\eta<\pi/2$. Let $\mathcal N_\eta$ be the space
of lapses whose Fourier coefficients vanish within distance
$\eta$ of $\pi_*$, using the periodic maximum distance.
All one-coordinate lapses belong to this space, including
the alternating wave along a single axis.

\begin{theorem}[Calibrated local measurements]\label{thm:read}
For some finite $A$ independent of $L$ there are complex linear
functionals $\Phi_{x,i}$, real on Hermitian forms, such that
\begin{gather}
 |\Phi_{x,i}(Z)|\le C\absA Z,\qquad
 \Phi_{x,i}(Z_N)=\partial_i^+N(x)\quad(N\in\mathcal N_\eta).
                                           \label{eq:exact}\\
 |\Phi_{x,i}(Z_y)|+|\Phi_{x,i}([H,Z_y])|
      \le C_m(1+\dist(x,y))^{-m} \quad (m\ge0)                  \label{eq:rapid}
\end{gather}
for every unit local form at $y$. The functionals may depend
on $H$, the splitting in \eqref{eq:AN}, the chosen ground
state and $\eta$. They are independent of $D$ and $w$.
For fixed $\eta$ the same $A$ and bounds work for all
splittings with specified uniform local bounds.
\end{theorem}

\begin{proof}
Let $\nabla N$ denote the three forward differences indexed
by their starting sites. Use all six ordered pairs $(i,j)$,
$i\ne j$, at each site. Normalize the rows in \eqref{eq:four}--%
\eqref{eq:real} by $a_\nu$ and call the resulting column of
functionals $T_b$. For the site indicator $\one_y$, $Z_{\one_y}$
is a uniformly bounded sum of smooth local forms of order at
most two, in the sense of the coefficient bounds in
\eqref{eq:form}. In fact the electric parts commute, the first
bracket has order at most one, and the scalar electric principal
part makes the second of order at most two. Disjoint even terms
commute. Move a derivative to the left if necessary.

By \eqref{eq:inf} and \eqref{eq:rate},
\begin{equation}\label{eq:err}
 T_b(Z_N)=MN+E_b N,\qquad
 |(E_b)_{\nu y}|\le C_m b^{-1}(1+\dist(x,y))^{-m},\quad
                  \sum_y(E_b)_{\nu y}=0 .
\end{equation}
Here $M$ has entries \eqref{eq:pair}, and the last identity
uses $Z_1=0$. We will invert the error on gradient data without
dividing by a small wave number.

For a matrix between any of these site-indexed arrays write
\[
 \|T\|_{[m]}=\sup_\nu\sum_\mu |T_{\nu\mu}|
          (1+\dist(x_\nu,x_\mu))^m .
\]
These norms are submultiplicative. In each row of $E_b$ replace
$N_y$ by $N_y-N_x$ and telescope on a shortest path. This gives
$E_bN=R_b\nabla N$, where
\begin{equation}\label{eq:path}
 \|R_b\|_{[m]}\le
       \sup_\nu\sum_y |(E_b)_{\nu y}|(1+\dist(x,y))^{m+1}
                     \le C'_m/b .
\end{equation}
The added power pays for path length. No spatial symmetry of
$E_b$ has been used.

We next give a translation invariant, rapidly decreasing matrix
$S$ with $SMN=\nabla N$ on $\mathcal N_\eta$. With
$v_i(q)=e^{\ii q_i}-1$ the symbol of $M$ is the column
\[
           u_{ij}(q)=v_i(q)(1+e^{\ii q_j})/2,\qquad i\ne j .
\]
Its common zeros are $0,\pi_*$. Indeed if $v_i\ne0$, both
other coordinates must be $\pi$ for this column to vanish,
which then forces $q_i=\pi$ as well. Near zero one can recover
$v_i$ by multiplying a fixed row $ij$ by $2/(1+e^{\ii q_j})$.
Denote this local matrix by $S_0$. Take a smooth even cutoff
$\zeta$ supported in this neighborhood and one near zero. Take
another smooth even cutoff $\xi$, zero near $\pi_*$ and one
outside the excluded neighborhood. The matrix
\begin{equation}\label{eq:symbol}
 S(q)=\xi(q)\left(\zeta(q)S_0(q)
           +(1-\zeta(q))\frac{v(q)u(q)^*}{u(q)^*u(q)}\right)
\end{equation}
is smooth with the evident extensions. It has the conjugation
symmetry for real data. Its periodized Fourier coefficients
have all weighted row norms bounded independently of $L$,
by integration by parts and summation over periodic images.

Consequently $ST_b(Z_N)=(I+Q_b)\nabla N$ on the stated space,
where $Q_b=SR_b$. Choose one $b$ so that
$\theta=\|Q_b\|_{[0]}<1/2$. For $n,m\ge1$,
\[
 \|Q_b^n\|_{[m]}\le n^m\theta^{n-1}\|Q_b\|_{[m]}.
\]
For each path of $n$ entries bound the weight of the endpoints
by $n^{m-1}$ times the sum of its $n$ individual weights,
then sum the absolute products. Hence the same Neumann series
converges in every integer weighted norm for this one $b$.
Set
\begin{equation}\label{eq:calibrate}
 \Phi=(I+Q_b)^{-1}ST_b,\qquad A=3b .
\end{equation}
The zeroth norm and \eqref{eq:upper} give the first bound in
\eqref{eq:exact}. The weighted norms and \eqref{eq:tails}
give \eqref{eq:rapid}. The formula proves exact recovery.
\end{proof}

\begin{corollary}[Visibility on the physical window]\label{cor:rank}
On $\mathcal N_\eta$ the kernel of $N\mapsto P_A Z_N P_A$
consists exactly of the constants, and
\[
       \|\nabla N\|_\infty\le C\absA{Z_N}\le C A^2\absA{A_N}.
\]
If the energy multiplicities inside this window are $m_E$
and $n_A=\rank P_A$, then
$n_A^2-\sum_E m_E^2\ge\dim\mathcal N_\eta-1$.
\end{corollary}
\begin{proof}
On the compressed space subtract $E_0+A/2$ from $H$. Its norm
is then at most $A/2$, so taking the commutator costs at most
$A$ in norm and kills scalars. Apply this twice. The double
commutator has zero entries within each equal-energy block.
Count the dimensions of the remaining blocks after complexification.
\end{proof}

\begin{example}[An invisible mode]\label{ex:corner}
Take $N_x=(-1)^{x_1+x_2+x_3}$. All endpoint averages vanish.
Distribute each local summand of $V$ equally over a nearby
pair of neighboring sites. Then $F_N=0$ as well. Thus even the
full operator $A_N$ vanishes for this nonconstant lapse. This
explains the exclusion of the corner in a uniform assertion over
splittings. Below we quantify the cost of narrowing the exclusion.
\end{example}

\subsection{When can every frequency be recovered?}
Write $\sigma_x=(-1)^{x_1+x_2+x_3}$. A family of measurement
rows based at $x$ will be called \emph{local on a fixed window}
if it satisfies the norm bound and the rapid decay bound
in \eqref{eq:exact}--\eqref{eq:rapid} with uniform constants,
without requiring the gradient identity. Such rows ignore
scalars. Throughout this section the window can be enlarged
by a fixed amount independent of the volume. Only the original
endpoint rule \eqref{eq:AN} is used.

The rows $M$ from \eqref{eq:pair} already produce all nearest
diagonal differences within each parity class. In site labels
let $T_i$ translate a function by $+e_i$. For $i<j$,
\begin{equation}\label{eq:par}
 D_{ij}^+=T_iT_j-1=M_{ij}+M_{ji},\qquad
 D_{ij}^-=T_iT_j^{-1}-1=T_j^{-1}(M_{ij}-M_{ji}).
\end{equation}
Write $\mathcal D$ for the column of these six differences.
In particular $\mathcal D$ has kernel $\Span\{1,\sigma\}$.
Indeed between two sites of equal parity one can use a shortest
coordinate displacement, pair its steps and replace each
double step $2e_i$ by $(e_i+e_j)+(e_i-e_j)$, with signs
reversed if needed. If the original distance is $r$, the new
path has length at most $r$ and remains within $2r$ of the
starting point. Even $L$ ensures consistency of the parity.

\paragraph{Routing on the two parity classes.}
Suppose a row $c_y$ based at $x$ has all absolute polynomial
moments bounded and annihilates $1$ and $\sigma$. Its sum on
each parity class is zero. In that class subtract the value
of $N$ at a root at distance at most one from $x$, then
telescope each difference on the paths just described.
This expresses $\sum c_y N_y$ as a row applied to $\mathcal D N$
with weighted absolute sum of order $m$ bounded by
$C_m\sum_y |c_y|(1+\dist(x,y))^{m+1}$. The estimate is uniform
on the tori and does not use translation symmetry.

\begin{theorem}[One missing frequency]\label{thm:criterion}
The following conditions on a family of boxes and splittings
are equivalent.
\begin{enumerate}
\item On a fixed window there are local rows that read
$\partial_i^+N(x)$ from $Z_N$ for all $x,i$ and all lapses.
\item On a fixed window there are local rows $\Psi_x$, one
at each site, with $|\Psi_x(Z_\sigma)|\ge c>0$ uniformly.
\end{enumerate}
It is sufficient in the second condition to have one such row
within a bounded distance of each site. In particular the first
condition holds if every magnetic plaquette is assigned to its
base site and each matter term is assigned intact to a nearby
site.
\end{theorem}
\begin{proof}
The first condition gives the second since
$\partial_i^+\sigma(x)=-2\sigma_x$. Moving row centers by
bounded distances changes only the constants. Taking Hermitian
parts after choosing a phase if needed, normalize
$\Psi_x(Z_\sigma)=\sigma_x$. Put $g_x(N)=\Psi_x(Z_N)$.
Then $g_x(1)=0$ and the coefficients $g_x(\one_y)$ have all
uniform polynomial moments by locality of $Z_{\one_y}$.
Each row of $\nabla N+2g(N)$, where $g_x$ is repeated for
all three components, annihilates $1,\sigma$. By routing and
\eqref{eq:par} there is a matrix $P$ with all weighted row
norms bounded and
\[
              \nabla N+2g(N)=P MN .
\]
By \eqref{eq:err}--\eqref{eq:path} the measurement $PT_b-2\Psi$
on $Z_N$ gives $(I+P R_b)\nabla N$. Choose $b$ large enough
for the same Neumann argument as in \eqref{eq:calibrate} and
use the larger of the two fixed windows. This proves sufficiency.

To obtain a concrete test, use $p=r$ in Lemma~\ref{lem:diff},
with the same square used twice. The proof of the filtering
estimate required only that the two letters be character loops.
In this calculation $I$ is just the four edges of $r$. Put
\begin{equation}\label{eq:anchor}
 b_r(N)=\frac{-12\lambda\,\operatorname{Re}
        \langle F\Omega,\mathcal C_r(F_N)\Omega\rangle}
             {\|F\Omega\|^2},
 \qquad c_r(N)=\frac14\sum_{y\text{ corner of }r}N_y
\end{equation}
for real lapses. The first expression defines a uniformly
bounded finite stencil, since $F_y$ must meet every charged
link to contribute, and $b_r(1)=1$. In \eqref{eq:diff} the
Fourier multipliers now give $2|r|^4=32$ for $F_N$ and
$-2|r|^2\sum_{e\in r}a_e=-32 c_r(N)$ for $V$.
The unfiltered real row in \eqref{eq:real} is consequently
\begin{equation}\label{eq:repeat}
       -384\lambda\|F\Omega\|^2\,\big(b_r(N)-c_r(N)\big).
\end{equation}
With base-site assignment $b_r(N)=N_x$. Thus the two terms in
parentheses at $\sigma$ are $\sigma_x$ and $0$.
More generally it suffices that $|b_r(\sigma)|\ge c'>0$
on squares within bounded distance of each site.
The error in \eqref{eq:repeat} after filtering is $O(1/b)$
on the checkerboard, by summing \eqref{eq:rate} over sites.
A fixed sufficiently large $b$ gives the required detectors.
\end{proof}

Condition 2 concerns one specified lapse, tested at an array
of sites. Mere nonvanishing in one matrix element somewhere in
the box does not provide the required uniform local lower bound.
The repeated-loop criterion is sufficient. Other degrees of
freedom might also detect the mode.

\begin{theorem}[Exact recovery within each parity class]\label{thm:balanced}
Suppose $Z_\sigma=0$. There are local rows on a fixed window
which recover $\mathcal D N$ from $Z_N$ for every lapse.
The kernel of $N\mapsto P_A Z_N P_A$ is exactly
$\Span\{1,\sigma\}$. Thus the lower bound in
Corollary~\ref{cor:rank} becomes $L^3-2$, and under
Theorem~\ref{thm:criterion}, condition 1, it becomes $L^3-1$.
\end{theorem}
\begin{proof}
Let $P_0$ denote the fixed row operation in \eqref{eq:par},
so $P_0M=\mathcal D$. In \eqref{eq:err}, $E_b$ now annihilates
$\sigma$ as well as $1$. Parity routing gives
$E_b=\widetilde R_b\mathcal D$ with
$\|\widetilde R_b\|_{[m]}\le C_m/b$.
Invert $I+P_0\widetilde R_b$ on the output of $P_0T_b$.
The kernel assertion follows from the paths above, and the
rank argument is the same as before.
\end{proof}

\subsection{The price of approaching the checkerboard}
The inability to read one mode does not account for the entire
loss of locality. We give matching bounds in the balanced
example where
\begin{equation}\label{eq:edgesplit}
 A_N=\sum_{e=(u,v)}\tfrac12(N_u+N_v)h_e,\qquad
                    W_e'=[H,[H,h_e]] .
\end{equation}
Here $h_e=\lambda D_e$ plus a uniformly local smooth multiplier,
and $\sum_e h_e=H$. This includes Example~\ref{ex:corner}.
The $W_e'$ have bounded local coefficients as in
\eqref{eq:form}. They are distinct from the character loops.
For $\eta=0$ let $\mathcal N_0$ mean all lapses orthogonal to
$\sigma$ in counting measure. Put $s_\eta=\min(L,\eta^{-1})$
with $s_0=L$.

\begin{theorem}[Sharp cost near the missing mode]\label{thm:price}
For $0\le\eta\le1$ and any row $\Psi$ reading
$\partial_i^+N(x)$ on $\mathcal N_\eta$,
\begin{equation}\label{eq:readcost}
                 \sum_e|\Psi(W_e')|\ge c s_\eta .
\end{equation}
With a single choice of energy window for all $\eta$ there
are such rows for which the sum is at most $Cs_\eta$ and
$|\Psi(Z)|\le Cs_\eta\absA Z$. Their action on a unit form
at distance $r$ and its commutator with $H$ is bounded by
\begin{equation}\label{eq:cut}
          C_m(1+r)^{-2}(1+\eta r)^{-m},\qquad m\ge0 .
\end{equation}
The matching lower bound concerns the sum in
\eqref{eq:readcost}. We do not assert a lower bound of that
size for the norm of the functional on the energy block.
\end{theorem}
\begin{proof}
Choose $j\ne i$ and the smallest positive allowed $s$ strictly
greater than $\eta$. Then $s\le\eta+2\pi/L$. For
$N_y=\sigma_y\cos(s(y_j-x_j))$ the derivative in direction
$i$ at $x$ has modulus two. The two Fourier components lie at periodic distance $s>\eta$
from $\pi_*$. Every average in \eqref{eq:edgesplit} has
modulus at most $\sin(s/2)\le(\eta+2\pi/L)/2$. Inserting
this lapse proves the lower bound, including at $\eta=0$.

By \eqref{eq:par} we can recover $M N$ from $\mathcal D N$
using fixed shifts and averages. For example
$2M_{ij}=D_{ij}^++T_jD_{ij}^-$ when $i<j$.
Use Theorem~\ref{thm:balanced} to read these rows, and apply
\eqref{eq:symbol} with a cutoff vanishing on the ball of
radius $\eta/2$ about $\pi_*$ and one outside the ball of
radius $\eta$. Use smooth cutoffs adapted to the maximum
norm by products in the three coordinates. At $\eta=0$ only
the point $\pi_*$ is assigned zero there. The formula near
zero is unchanged. Near $\pi_*$, $|u(q)|$ is comparable to
$|q-\pi_*|$, as each coordinate occurs in an averaging
factor with a nonvanishing difference factor. Thus the
multiplier is of order $-1$ in the distance from $\pi_*$,
with derivative bounds $C_\alpha|q-\pi_*|^{-1-|\alpha|}$
uniform in the cutoff. Translate the singularity to zero by
checkerboard modulation and apply the dyadic estimate in
Lemma~\ref{lem:green} below. Only shells of radii at least
$c\max(\eta,1/L)$ occur, giving \eqref{eq:cut}. Convolving
with the rapid rows from Theorem~\ref{thm:balanced} preserves
this bound by the triangle inequality. Summing the kernel
over the box gives $Cs_\eta$ and both upper bounds.
\end{proof}

In particular a family of neighborhoods shrinking to the corner
cannot have the rapid bounds of Theorem~\ref{thm:read} with
uniform constants for all splittings. This obstruction is
caused by the energy assignment. The spatial cost of closing
the two time brackets, considered next, occurs even when the
entire gradient is locally visible.

\section{The cost of the two time brackets}\label{sec:cost}
\subsection{A finite-volume identity}
Fix $\Phi=\Phi_{0,1}$ from Theorem~\ref{thm:read}. For the
remainder of this section the lapse depends on $x_1=j$. Let
$N^{[j]}$ be the indicator of slice $j$ and put
\begin{equation}\label{eq:k}
 k_j=\Phi(B_{N^{[j]}}),\qquad
 \bar k=L^{-1}\sum_j k_j,\qquad
 e_j=\Phi([H,R_{N^{[j]}}]+\ii R_{\del N^{[j]}}).
\end{equation}
All three quantities are real. Indices on the cycle are taken
modulo $L$. The bracket error $e$ has zero sum because $A_1=H$.
The constant part of $k$ is undetermined by these two tests.

\begin{theorem}[Profile and stability]\label{thm:profile}
For $j=1,\ldots,L$ define
\[
             s_j=\frac{j-1/2}{L}-\frac12 .
\]
For any $D,w$,
\begin{equation}\label{eq:profile}
 k_j-\bar k=s_j-(G_L*e)_j,\qquad
 G_L(u)=\frac{u}{2}-\frac{u^2}{2L},\quad 0\le u\le L
\end{equation}
with periodic extension and unnormalized convolution.
If both time residuals vanish modulo scalars on $P_A$ for
every such lapse and its gradient shift, then
\begin{align}
 \inf_{a\in\R}\sum_{j=1}^L |k_j-a|&=L/4,&
 \Phi(B_{N_q})&=-1/d\qquad(0<q\le\pi).            \label{eq:equalities}
\end{align}
More generally let
$\epsilon_N=\sup_{\|N\|_\infty\le1}\absA{R_N}$ on these lapses,
and $\epsilon_D=\sup_{\|\beta\|_\infty\le1}\absA{R_\beta}$
on axial gradient shifts. Then
\begin{equation}\label{eq:stable}
 \|G_L*e\|_\infty\le
 \min\left\{\tfrac{L}{8}\|e\|_1,\,
         C\left(\tfrac{AL}{8}\epsilon_N+\tfrac12\epsilon_D\right)\right\}.
\end{equation}
The cost on the left of \eqref{eq:equalities} changes by at
most $L\|G_L*e\|_\infty$.
\end{theorem}
\begin{proof}
Apply \eqref{eq:elim} and \eqref{eq:exact} to get
\begin{equation}\label{eq:edge}
 \sum_j e_j N_j=N_1-N_0-\sum_j k_j\Delta N_j,\qquad
           \Delta k=\one_{\{1\}}-\one_{\{0\}}-e .
\end{equation}
The periodic second difference of $G_L$ is $\one_{\{0\}}-1/L$.
The mean-zero solution for the dipole is $G_L(j-1)-G_L(j)=s_j$,
which proves \eqref{eq:profile}. For even $L$ the entries come
in opposite pairs, zero is a median and $\sum|s_j|=L/4$.
Moreover $N_q(1)-N_q(0)=d$. Inserting the wave in
\eqref{eq:edge} at $e=0$ proves the second equality, including
the Nyquist frequency.

The first stability estimate follows from $0\le G_L\le L/8$.
For the second use the lapse $N_l=G_L(j-l)$ in the definition
of $e$. Its gradient has sup norm at most $1/2$. Use
$\absA{[H,R_N]}\le A\absA{R_N}$ and \eqref{eq:exact}. Finally,
distance to the constants is Lipschitz in the $\ell^1$ norm.
\end{proof}

For example, $\epsilon_N=o(1/L)$ and $\epsilon_D=o(1)$ preserve
the profile uniformly up to an additive constant and $o(1)$.
For $1\le j<L/2$ the exact difference $k_j-k_{1-j}$ equals
$2s_j$. Many pairs at distances comparable to the box size
have a difference bounded away from zero. The coefficient
$1/4$ is the cost after applying $\Phi$, not a universal
operator-norm coefficient.

\subsection{Waves and spatial decay}
From \eqref{eq:edge} at an arbitrary error,
\begin{equation}\label{eq:trade}
 \big|d+d^2\Phi(B_{N_q})\big|
       \le C\big(A\absA{R_{N_q}}+d\,\absA{R_{\gamma_q}}\big).
\end{equation}
This proves part 1 of Theorem~\ref{thm:main}. The distinction
between $o(q)$ for the first error and $o(1)$ for the error
of the unit shift is essential. For the unshifted wave
$\sin(qj)$, $d$ on the left inside the absolute value becomes
$\sin q$. Thus the same long-wave conclusion holds with the
cosine shift sampled at half-integers.

If $w_t$ is uniformly local, \eqref{eq:rapid} and
\eqref{eq:B} give $\sum_j(1+\dist(j,0))^m|k_j|\le C_m$ for
every $m$. In particular $|\Phi(B_{N_q})|\le C d$ by the
first moment and $|N_q(0)|=d/2$. This proves \eqref{eq:lower}.
One also obtains a bound for arbitrary axial lapses,
\begin{equation}\label{eq:packet}
 C\big(A\absA{R_N}+\absA{R_{\del N}}\big)
     \ge\|\del N\|_\infty-C'\|\Delta N\|_\infty,
\end{equation}
by choosing the row at a maximal difference.

For a bounded envelope $\omega$, sum \eqref{eq:rapid} first
over geometry components at $y$ and then over matter centers
$x$. The two terms in $B$ have the same spatial estimate, so
for $m>3$,
\begin{equation}\label{eq:sum}
 \sum_j|k_j|
 \le C_m\sum_{x,y}(1+\dist(x,0))^{-m}\omega(\dist(x,y))
 \le C'\sum_{r=0}^{3L}(1+r)^2\omega(r).
\end{equation}
Here and below take integer cell distances. If
$\omega(r)=o((1+r)^{-2})$, the last sum is $o(L)$ by
Ces\`aro averaging. For $q=2\pi/L$ its contribution multiplied
by $d^2$ is $o(d)$ in \eqref{eq:trade}. This proves part 2 of
Theorem~\ref{thm:main}. In particular the obstruction concerns
both geometric slots even if the spatial generator has no
range bound.

\begin{corollary}[A lower bound at macroscopic separations]\label{cor:far}
Suppose that the two time equations close on the window for
the axial tests. Let $c_{xy}$ be the total absolute weight of
the unit forms at $x$ for all the geometric components at $y$
in a representation of $w_t$. If these weights are uniformly
bounded, then for some $m>3$ and $c>0$,
\[
 \sum_{\dist(x,y)\ge L/16}
         (1+\dist(x,0))^{-m}c_{xy}\ge cL .
\]
The conclusion persists if the right side of \eqref{eq:stable}
is $o(1)$.
\end{corollary}
\begin{proof}
For integers in $L/8+1\le j\le L/4$ compare slices $j$ and
$1-j$. Their differences in modulus are at least $1/3$
for large boxes. Thus slices at distance at least $L/8$ carry
total absolute weight at least $c'L$. Repeat the first estimate
in \eqref{eq:sum} over these slices only. Pairs with
$\dist(x,y)<L/16$ have $\dist(x,0)\ge L/16$ there.
Even counting $L^6$ pairs, their contribution is $O(L^{6-m})$.
Choose $m>6$ and absorb this error.
\end{proof}

\subsection{A response on every spatial scale}\label{sec:annuli}
We now use three-dimensional lapses. Fix a row $\Phi=\Phi_{x,i}$
of Theorem~\ref{thm:read} at a fixed $\eta$. For each of the
six independent symmetric tensor components $a$ let $E^a_y$
be its unit impulse at cell $y$ on the appropriate grid.
Define the nonnegative response
\begin{equation}\label{eq:W}
 W_{x,i}(y)=\sum_a\left(
   |\Phi(w_t(E^a_y,0))|
       +|\Phi(\ii[H,w_t(0,E^a_y)])|\right).
\end{equation}
This quantity depends on the calibrated measurement. It is
independent of the representation of the vertex by local forms.
In particular it is unchanged by adding scalars or by changing
the vertex outside the compressed block. For real inputs it is the largest absolute reading at
this cell when the twelve individual coefficients in the two
slots can be chosen independently in $[-1,1]$. Use the periodic maximum distance $r(x,y)$ on
cell labels in this subsection.

\begin{theorem}[Annular lower bound]\label{thm:shell}
There are uniform $R_0,C,c>0$ such that, for every site $x$,
direction $i$ and $R_0\le R\le L/12$, a real lapse $N_R$
with $\|N_R\|_\infty\le C R$ and $\|\del N_R\|_\infty\le C$
satisfies
\begin{equation}\label{eq:shell}
 C\left(A\absA{R_{N_R}}+\absA{R_{\del N_R}}\right)
 +\frac{C}{R}\sum_{R/2\le r(x,y)\le3R} W_{x,i}(y)\ \ge\ 1 .
\end{equation}
Consequently exact closure on all lapses and their gradient
shifts forces a sum of at least $cR$ on each such annulus.
This holds without a locality assumption on the vertex.
\end{theorem}
\begin{proof}
Choose a smooth real cutoff $\psi$ on $\R^3$ equal to one on
the unit cube in maximum norm and zero outside the cube of
radius two. In local integer coordinates $u$ centered at $x$
put $N_R(x+u)=u_i\psi(u/R)$. Its periodic extension is smooth
across the cut. Both geometric data in \eqref{eq:ZU} involve
second differences only. They vanish in the affine part and
outside the support, apart from a bounded grid margin. Each
entry is bounded by $C/R$ by integrating the second derivatives
over the difference cells. Their cell labels lie in the
annulus in \eqref{eq:shell} for large enough $R$.

To use \eqref{eq:exact} we must account for the frequencies
outside $\mathcal N_\eta$. Compare $N_R$ with a lapse depending
only on $u_i$ which equals $u_i$ for $|u_i|\le R$, vanishes
for $|u_i|\ge 2R$, and is bounded by $2R$. Its reading is
exactly one. The difference vanishes on the cube of radius
$R$ and is bounded by $4R$. Applying \eqref{eq:rapid} to
the site forms $Z_{\one_y}$ shows that
$\Phi(Z_{N_R})=1+O_m(R^{-m})$ for every $m$. Apply
\eqref{eq:elim}, use the commutator bound on the window and
expand the geometric data in components in \eqref{eq:W}.
Increasing $R_0$ proves the result.
\end{proof}

If the two errors are bounded on unit inputs by $\epsilon_N$
and $\epsilon_D$ for all three-dimensional lapses and gradient
shifts, the same conclusion holds on scales with
$AR\epsilon_N+\epsilon_D$ sufficiently small. Thus better
accuracy forces the response to extend to larger distances.

\begin{corollary}[Critical summability]\label{cor:lp}
Under exact closure as in Theorem~\ref{thm:shell}, each row
$W=W_{x,i}$ satisfies the following bounds, with counting
measure and constants independent of the row and the box:
\begin{equation}\label{eq:lp}
 \|W\|_p\ \ge\ c_p
 \begin{cases}
 L^{3/p-2},&1\le p<3/2,\\
 (\log L)^{2/3},&p=3/2,\\
 1,&3/2<p\le\infty .
 \end{cases}
\end{equation}
These orders are attained simultaneously. The comparison
solution has $\sup_{\tau>0}\tau\,\#\{y:W(y)>\tau\}^{2/3}\le C$
uniformly. Uniform weak $\ell^{3/2}$ is therefore attainable
while uniform strong $\ell^{3/2}$ is impossible.
If $W(y)\le C(1+r(x,y))^{-2}$, a positive fraction of each
annulus has $W(y)\ge c'(1+r(x,y))^{-2}$.
\end{corollary}
\begin{proof}
Each annulus has at most $C R^3$ sites. H\"older's inequality
gives $\sum_{\rm annulus}W^p\ge c_p R^{3-2p}$ for finite
$p$, and the maximum is at least $c/R^2$. Take the largest
scale for $p<3/2$, disjoint scales $R=8^jR_0$ for $p=3/2$,
and a fixed scale for $p>3/2$. Under the stated pointwise
upper bound, entries below $c'/(1+r)^2$ contribute at most
half the lower bound if $c'$ is small enough. The remaining
mass requires at least $c''R^3$ entries.

For attainment apply \eqref{eq:rapid} to the time vertex in
Theorem~\ref{thm:solve} below. The convolution of its envelope
with a rapidly decreasing kernel gives $W(y)\le C(1+r)^{-2}$.
Summing powers and counting the sites in a ball of radius
$C\tau^{-1/2}$ gives the claimed upper bounds.
\end{proof}

\begin{corollary}[Testing only long waves]\label{cor:soft}
Suppose the entries \eqref{eq:W} are uniformly bounded.
Let $\rho_q^2=4\sum_j\sin^2(q_j/2)$ and $n_q(y)=e^{\ii q\cdot y}$.
For some $q_0>0$, suppose that on all modes $0<\rho_q<q_0$
\begin{equation}\label{eq:soft}
 A\absA{R_{n_q}}+\absA{R_{\del n_q}}\le \rho_q\,\epsilon(\rho_q)
\end{equation}
with a common bounded $\epsilon(s)\to0$ as $s\downarrow0$.
Then the annular lower bound $cR$ and \eqref{eq:lp} still
hold for sufficiently large $R_0$. Real sine and cosine
tests with these bounds suffice.
\end{corollary}
\begin{proof}
Use a smooth real even multiplier $P$ supported in this
low-frequency ball together with zero, equal to one near
zero and supported away from the excluded corner. Its kernel
has all absolute polynomial moments uniformly bounded and
sum one. For the preceding $N_R$, the forward derivative of
$PN_R$ at $x$ is $1+O_m(R^{-m})$ by the affine interior.
The two geometric data commute with this convolution in
cell labels. Before convolution they have $\ell^1$ norm at
most $C R^2$ and support between radii $R-O(1)$ and $2R+O(1)$.
After convolution their sup norms remain $O(1/R)$ and the
total leakage outside $[R/2,3R]$ is $O_m(R^{-m})$ by the
kernel moments. The latter costs $o(1)$ in the bounded rows.

With Fourier coefficients normalized by $L^{-3}$, discrete
summation by parts gives
\[
 |\widehat N_R(q)|\le C_m R^4 L^{-3}(1+R\rho_q)^{-m}.
\]
Indeed the $\ell^1$ norm of any $m$th coordinate difference
is at most $C_m R^{4-m}$, and one may use a coordinate of
maximal symbol modulus. Hence $\sum_q\rho_q|\widehat N_R(q)|$
is uniformly bounded, with a vanishing tail on $R\rho_q>B$
as $B\to\infty$. This follows by counting at most
$C(Ls)^3$ nonzero modes with $\rho_q\le s$ for $s\gtrsim L^{-1}$.
By \eqref{eq:soft} the residual for $PN_R$ is $o(1)$, first
taking $B$ large and then $R$ large on the remaining modes.
The constant mode has no residual. Apply \eqref{eq:elim}
to $PN_R$ to conclude.
\end{proof}

The hypothesis on $W$ follows, for instance, from any common
bounded envelope by \eqref{eq:rapid}. The last corollary needs
waves in all directions in a fixed neighborhood of zero.
The axial test alone yields the profile and lowest-mode
obstruction, without this stronger conclusion at every center
and scale.

\section{A coupling attaining the critical decay}\label{sec:lift}
We construct a comparison for the same matter equation on every
finite torus. The lower bound did not impose any choice of
uniform spatial charges. We first set them to zero and then
explain how to restore discrete translations.

\subsection{A current and two inverse differences}
Write $A_N=\sum_x N_x h_x$. Only overlapping densities contribute
to
\begin{equation}\label{eq:current}
 [H,A_N]/\ii=\frac1{2\ii}\sum_{x,y}(N_y-N_x)[h_x,h_y]
                     =D^{\rm loc}[\del N].
\end{equation}
To obtain the last expression, telescope each difference along
a shortest coordinate path, choosing one order of coordinates
for all paths. The coefficients of the link differences are
local Hermitian gauge-invariant currents of differential order
at most one. Indeed all the electric sums commute and only
boundedly many paths pass through a given link. Let
\[
           D[\beta]=D^{\rm loc}[\beta-\bar\beta]
\]
where each component mean is subtracted on its own grid. Since
periodic gradients have zero mean, \eqref{eq:current} still
holds. The four constant tests have commuting generators.

For a plane mode $q$ use phases at the actual grid positions.
Put $d_i(q)=2\sin(q_i/2)$, $\rho_q=|d(q)|$. Then the two
blocks of \eqref{eq:K} have symbols
\[
    \ii(d\beta^t+\beta d^t),\qquad
           (\rho_q^2 I-dd^t)N/(2\chi).
\]
Define $Jz=(J_N P,J_\beta h)$ by zero on constants and by
\begin{equation}\label{eq:J}
  J_\beta h=\Delta^{-1}\big(\operatorname{div}h
                      -\tfrac12\del\tr h\big),\qquad
  J_N P=-\chi\Delta^{-1}\tr P
\end{equation}
on the other modes. Here $(\operatorname{div}h)_i=\sum_j\del_j h_{ij}$.
The divergence of a symmetrized derivative minus half the
gradient of its trace is $\Delta\beta$, and
$\tr(\del\del N-I\Delta N)=-2\Delta N$.
Thus $JK_X=X$ for mean-zero tests, with bounds $C/\rho_q$
and $C/\rho_q^2$ on the shift and lapse inverses.
The real-space formula respects the Nyquist grids.

\begin{lemma}[Periodic kernels]\label{lem:green}
On a torus of dimension $d\ge2$, let a periodic multiplier be
smooth off zero, set equal to zero at zero, and satisfy
$|\partial^\alpha m(q)|\le C_\alpha|q|^{-1-|\alpha|}$
near zero, with uniform smooth bounds away from it. Its kernel
is bounded by $C(1+r)^{1-d}$ at periodic distance $r$.
If the multiplier vanishes for $|q|\le c\eta$, it gains the
additional factor $C_k(1+\eta r)^{-k}$ for every $k$. These
conclusions also hold after modulation to a grid frequency.
\end{lemma}
\begin{proof}
Use a smooth partition into shells $|q|\asymp s$ for dyadic
$s$ near zero and one smooth piece away from zero. Rescaling
and integrating by parts gives
$C_M s^{d-1}(1+s|u|)^{-M}$ for each infinite-lattice Fourier
coefficient at $u$ of the shell multiplier. Sampling periodizes
these coefficients over $u+L\Z^d$. Only shells with $sL\ge c'$
are sampled. For $M>d$ the sum over images has the same
bound with periodic distance, by using a shortest representative
and summing the other images against $(sL|n|)^{-M}$. Summing
above and below $(1+r)^{-1}$ gives the bound. If $s\ge c''\eta$
throughout, increase $M$ by $k$ and extract the stated factor.
\end{proof}

In integer cell labels the entries of $J_\beta$ are linear
combinations of $\Delta^{-1}$ times a forward or backward
difference. Lemma~\ref{lem:green} in dimension three gives the
bound $C(1+r)^{-2}$. We also need the lemma in dimension six.

\subsection{All test pairs}
\begin{theorem}[Finite-volume solution]\label{thm:solve}
There are real linear matter generators and real bilinear mixed
terms with Hermitian values on real inputs, satisfying
$\RR(X,Y)=0$ on the smooth physical core for all pairs.
They retain \eqref{eq:AN} and can be chosen with
\begin{equation}\label{eq:wt}
             w_t(h,P)=\ii[H,D^{\rm loc}[J_\beta h]] .
\end{equation}
This time vertex has envelope $C(1+r)^{-2}$ and uses only $h$.
With zero uniform spatial charges there is a single
representation of the full bilinear map by the forms
\eqref{eq:form} such that
\begin{equation}\label{eq:joint}
            \sum_z c_{xyz}\le C(1+\dist(x,y))^{-2}.
\end{equation}
Here $c_{xyz}$ is the sum of absolute coefficients at matter
center $x$ for geometry impulses at $y$ and generator test
impulses at $z$, summed also over component types. Thus all
$w_Y$ for $\|Y\|_\infty\le1$ have the same envelope in the
geometry input. For a unit geometry wave $q\ne0$ the coefficient
bound per matter center for $w_t$ itself is $C/\rho_q$.
\end{theorem}

\begin{proof}
Put $E(X,Y)=[m_X,m_Y]/\ii-m_{s(X,Y)}$. The required equation is
\begin{equation}\label{eq:algebra}
                w_Y(K_X)-w_X(K_Y)=E(X,Y).
\end{equation}
First take pure types (lapse or shift) of definite momenta.
Assign a weight $\alpha(X,Y)$ to the first slot. Give all
weight to nonconstant shifts, dividing equally if both are
available. With two lapses of momenta $q,r$ and at least one
nonzero frequency, assign the first slot weight
\[
                    \alpha(q,r)=\frac{\rho_q^2}{\rho_q^2+\rho_r^2}.
\]
With a nonconstant lapse and a constant shift, give the lapse
all the weight. A constant slot always has weight zero. With two constants both weights
are zero and $E=0$. Otherwise $\alpha(X,Y)+\alpha(Y,X)=1$.

For $Y$ of pure type and momentum $r$, and geometry mode $z_q$,
take
\[
 w_{Y_r}(z_q)=\sum_{\sigma=N,\beta}
     \alpha(\sigma_q,Y_r)\,E\big((J z_q)_\sigma,Y_r\big).
\]
The component notation includes its embedding as a pure test.
The rule is independent of wave amplitudes. Summing over
types and momenta defines a bilinear expression. The two
weighted terms add to $E$ by antisymmetry and the inverse
property of $J$. Simultaneous complex conjugation of the input
waves leaves the weights unchanged and the real-space inverse
is real. The resulting terms preserve the smooth Gauss core.

For $Y=t$ the lapse part $E((N,0),t)$ is zero by
\eqref{eq:current}, and the shift part is $\ii[H,D[\beta]]$.
This proves \eqref{eq:wt}. Each current commuted with $H$
has order at most two with bounded local coefficients, because
the electric principal symbol is scalar. Writing a second
derivative as a form with one derivative on each side costs
only a local first derivative of its coefficient. Lemma~\ref{lem:green}
now gives the envelope.

We prove the stronger joint coefficient estimate. Set
$K_s(r)=(1+r)^{-s}$. Projecting a test to its mean or
subtracting its mean has absolute row sum at most one or two.
Likewise all fixed shifts, differences and interpolations
have bounded row sums. For clarity, in a bilinear expression
let the geometric input be a unit impulse at $y$. We will
sum absolute coefficients over all test inputs $z$ before
taking any test values.

\emph{At least one shift.}
Write $Y=(M,\gamma)$, $u=J_\beta h$ and $n=J_N P$. The
contributions with at least one shift in the pair are
\begin{equation}\label{eq:withshift}
 E((0,u),(M,0))
 +\tfrac12 E((0,u),(0,\gamma+\bar\gamma))
 +E((n,0),(0,\bar\gamma)).
\end{equation}
This follows by separating the constant and nonconstant parts
of $\gamma$ in the weights. In the first two terms the entries
of $u$ near a matter center $x$ cost $C K_2(\dist(x,y))$ and
$u$ has zero mean. Commutators of the local current with
another local current or a density involve boundedly many
overlaps. They have order at most two, even for matrix
coefficients, since the electric principal part of a density
is scalar. Their other factor is a test row of bounded
absolute sum. Products in the target \eqref{eq:s} obey the
same bound. When $D$ subtracts the mean of a target shift
the additional cost is bounded by
\[
      C L^{-3}\sum_{x'} K_2(\dist(x',y))\le C L^{-2},
\]
which is admissible everywhere. In the last term of
\eqref{eq:withshift}, $D[\bar\gamma]=0$ leaves only
$A_{\bar\gamma\cdot\del n}$ with the indicated interpolation.
Its difference of $J_N$ again has a kernel of order $K_2$.

\emph{Two lapses.}
The remaining contribution is
$E((n_q,0),(M_r,0))$ with weight
$\rho_q^2/(\rho_q^2+\rho_r^2)$. Since $n_q=\chi\tr P_q/\rho_q^2$
for $q\ne0$, the effective multiplier on the two inputs is
\[
       \frac{\chi}{\rho_q^2+\rho_r^2}
       \quad\text{times the numerator from }E((N_q,0),(M_r,0)).
\]
Here $N_q$ denotes a unit lapse mode. We may include $q=0$
for $r\ne0$ since $E(t,(M_r,0))=0$ by \eqref{eq:current}.
Set the pair of zero frequencies to zero.

For the commutator, group an overlap $(x,x+a)$ with its
reverse. After taking out the common phase at $x$, the
factor multiplying $[h_x,h_{x+a}]$ is proportional to
$e^{\ii r\cdot a}-e^{\ii q\cdot a}$, with $a$ uniformly
bounded. For the target $N\del M-M\del N$, each summand
contains a forward or backward difference on one input.
In cell labels all additional factors are trigonometric
polynomials of uniformly bounded degree. Thus, before any
mean subtraction, the numerator vanishes at $(0,0)$ and
the pair multiplier satisfies Lemma~\ref{lem:green} in
dimension six. This calculation is on the two test inputs,
so no translation invariance of the matter coefficients is
required. For the input cells $y,z$ we obtain a bound
\[
 C K_5(\dist(x,y)+\dist(x,z)),\qquad
 \sum_z K_5(\dist(x,y)+\dist(x,z))
                 \le C K_2(\dist(x,y)).
\]
The last inequality follows by summing three-dimensional
shells. Subtracting the mean target again costs $O(L^{-2})$.
This proves \eqref{eq:joint}. Summing also in $y$ gives a
per-center bound $CL$ for arbitrary unit inputs. In the
time vertex the direct Fourier bound is $C/\rho_q$ by
\eqref{eq:J} and \eqref{eq:wt}.
\end{proof}

This proves part 3 of Theorem~\ref{thm:main}. In this solution
$B_1=0$, so $k$ itself has mean zero and equals the profile
in Theorem~\ref{thm:profile}. The inverse power in the response
is therefore attained on the same physical window.

\begin{corollary}[Uniform translations]\label{cor:translations}
Let $P_i^{\rm tr}$ be commuting self-adjoint operators commuting
with $H$ and preserving the smooth physical core. One can replace
$D$ by
\[
 D^{\rm loc}[\beta-\bar\beta]+\sum_i\bar\beta_i P_i^{\rm tr}
\]
in the solution, retaining \eqref{eq:wt} and its spatial bound.
\end{corollary}
\begin{proof}
The constant pairs still have $E=0$ and the mean of $\del N$
vanishes. Hence the same weighted solution works. The range
of $J_\beta$ has zero mean, leaving $w_t$ unchanged.
\end{proof}

In Example~\ref{ex:matter} the commuting signed one-step
translations $T_i$ permit $P_i^{\rm tr}=\operatorname{Arg}(T_i)$
by finite spectral calculus, with $\exp(\ii P_i^{\rm tr})=T_i$.
They preserve the core since the translations have finite order.
This choice reproduces the discrete translations. We assert no
local generator of continuous translations and no coefficient
bound for the other vertices after this substitution.

\section{Changing the electric energy assignment}\label{sec:cross}
Endpoint sampling makes the finite-box calibration transparent.
One might try to remove the first difference by modifying the
central kinetic terms in a spatially inhomogeneous way. We give
a separate long-wave test for this possibility.

Keep $H$ unchanged. In the lapse replace the central part of
\eqref{eq:AN} by
\begin{equation}\label{eq:cross}
                  \lambda\sum_{e,f} a_{ef}(N)n_e n_f .
\end{equation}
Here $a(N)$ is a real symmetric matrix linear in $N$ with
$a(1)=I$. The entries are scalar coefficients independent of
the link variables. In $a_{ef}(N)=\sum_y a_{ef,y}N_y$ the
coefficients are uniformly bounded and vanish unless $e,f,y$
are within fixed range of each other. The remaining simple
Casimirs may be assigned using any bounded fixed-range linear
stencils normalized separately to one. The $F_x$ obey the
same conditions as before. In particular the central terms can
include off-diagonal products that cancel in the sum for $N=1$.

\begin{theorem}[A bound for general lapses]\label{thm:cross}
For this class, there is a finite volume-independent ceiling
$A$ such that, for a uniformly local $w_t$ and arbitrary $D$,
\begin{equation}\label{eq:general}
 A\absA{R_N}+\absA{R_{\del N}}
      \ \ge\ c\|\del N\|_\infty-C\|\del\del N\|_\infty .
\end{equation}
The norms on the right are maxima over sites and components.
In particular \eqref{eq:lower} persists. The $o((1+r)^{-2})$
obstruction at the lowest axial mode and the comparison
\eqref{eq:wt} also persist. The measurement in this proof may
depend on $N$.
\end{theorem}

\begin{proof}
Write $M_1=\|\del N\|_\infty$, $M_2=\|\del\del N\|_\infty$.
Take $M_1>0$, choose an edge realizing it and, after relabeling
axes and reversing the sign of $N$ if necessary, put the edge
at the origin in direction 1 with positive difference.
Use a patch of $J$ by $J$ oriented $12$ squares starting
at this origin. Here $J$ is large but fixed before $L$.
Let $p$ be the sum of the $23$ squares starting along direction
2 on all $(J+1)J$ vertical edges in the patch. Thus on the patch
$p$ equals one on vertical edges and zero on horizontal edges.
The returning vertical edges are one layer above. All entries
of $p$ are bounded independently of $J$. For each face $r$ in
the patch, $p\cdot r=0$.

For a patch edge $e$ starting at $y$ the normalization of the
matrix gives
\[
 (a(N)p)_e=N_y p_e+\sum_{f,z}a_{ef,z}p_f(N_z-N_y)
                 =N_y p_e+O(B M_1)
\]
with an absolute error bounded by $B M_1$ for a fixed $B$.
Summing $r\cdot a(N)p$ over the faces cancels all interior
edges in the error. The main term is the sum of the $J^2$
forward horizontal differences. Each differs from the selected
one by at most $2J M_2$. Consequently some face satisfies
\begin{equation}\label{eq:stokes}
       r\cdot a(N)p\ge (1-4B/J)M_1-2J M_2 .
\end{equation}
Choose $J>8B+1$. The box may be taken large enough to embed
the patch and its support neighborhoods without identification.

Under conjugation by $W_c$, the nonconstant increment of
\eqref{eq:cross} is $12\lambda S_{a(N)c}$. Lemma~\ref{lem:diff}
therefore holds with matrix products in place of componentwise
ones. Enlarge the set $I$ of central translations by the fixed
interaction neighborhood of the loops so that $a(N)p$ and
$a(N)r$ are supported in $I$. Extend $r$ by zero on all extra
links. This ensures that the Fourier projection still turns
every $\delta_b$ in the formula into $b\cdot r$. The assumption
on the four-link mode excludes matter contributions even in
this enlarged projection. The unfiltered row divided by $a_\nu$
now yields exactly $r\cdot a(N)p$.

The site forms $Z_{\one_y}$ still have order at most two and
uniform smooth coefficients. Indeed the new central terms
commute with the electric Hamiltonian. Proposition~\ref{prop:filter}
applies with constants allowed to depend on $J$. By subtracting
the lapse at the anchor and summing \eqref{eq:rate} against
$|N_y-N_0|\le\dist(0,y)M_1$, the change of the normalized
measurement is at most $C_J M_1/b$. Choose $b$ large enough
that this is at most $M_1/4$. The filtered measurement of
$\Bcal(N)$ is bounded by $C_J M_2$ from \eqref{eq:tails} and
uniform locality. Substituting into \eqref{eq:elim} proves
\eqref{eq:general}.

For the lowest axial wave, $\|\del N_q\|_\infty=d$ and
$\|\del\del N_q\|_\infty\le d^2$. Under the weaker envelope
the argument of \eqref{eq:sum} bounds the measured geometric
term by $d^2 o(L)=o(d)$, with constants uniform for the selected
patch. Finally, all electric parts of the individual densities
commute with each other and have scalar principal symbols.
Thus the current and the comparison proof still apply.
\end{proof}

\section{Scope and open questions}
Two different long-range costs have emerged. The first can
be removed by a choice of magnetic energy assignment. The
second survives this choice. The following summary gives the
test domain in each case.
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.32\linewidth}p{.33\linewidth}@{}}
\toprule
Question & Conditions & Conclusion\\
\midrule
Recover the ordinary gradient
 & All splittings, fixed distance from $\pi_*$
 & Rapid decay on a fixed window (Theorem~\ref{thm:read})\\[3pt]
Recover all frequencies
 & Local checkerboard detection, e.g.\ base-site magnetic energy
 & Rapid decay on a fixed window (Theorem~\ref{thm:criterion})\\[3pt]
Approach the missing mode
 & Edge splitting \eqref{eq:edgesplit}, omit only $\pi_*$
 & Optimal total cost of order $L$ in \eqref{eq:readcost}\\[3pt]
Close the two time brackets
 & All three-dimensional lapses, any spatial charge
 & Absolute response at least $cR$ on each annulus (Theorem~\ref{thm:shell})\\[3pt]
Solve the matter equation
 & All bounded tests, uniform spatial charges zero
 & One representation with the simultaneous bound \eqref{eq:joint}\\
\bottomrule
\end{tabular}
\end{center}

The proof detects an obstruction after imposing every internal
Gauss constraint. It uses neutral loops, a local magnetic Fourier
coefficient and the normalization of the electric energy. It
does not require a dispersive particle excitation, a unique
ground state or a mass gap. The sharp spatial power concerns
the dependence of a fixed-range matter form on the position
of a geometry input. A product with unbounded matter diameter
or with more than one electric derivative on either external
vector need not admit this description.

Three limitations matter for interpreting the result. First,
the lower bound on a window is witnessed by some matrix
elements in that window. There is no ground-to-ground signal
of $[H,[H,A_N]]$. A shrinking window would require additional
spectral information. Second, the perturbative equation fixes
the geometric variation and the matter part of the leading
generator. Field-dependent electric principal symbols, extra
reference fields or a change in the leading generators call
for a new test. Third, the comparison establishes solvability
of the specified coefficient of the bracket. It leaves open
the purely geometric equations, higher orders and a continuum
limit satisfying the full constraint algebra.

\paragraph{Data and reproducibility.}
No experimental data are used. The accompanying Python script
\texttt{RD07\_Checks\_v2.py} checks finite circulation and charge
identities, calibration on synthetic errors, the periodic profile,
the checkerboard criteria, annular tests, the
real-grid inverses and the two-input Green kernel of the
comparison. The finite calculations do not establish the
uniform propagation estimates.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\clearpage
\begingroup
\fontsize{9.45pt}{11.25pt}\selectfont

\endgroup
\end{document}